\documentclass[11pt]{article}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,kpfonts,url}
\newtheorem{theorem}{Theorem}[section]\newtheorem{prop}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}
\newcommand{\OO}{\mathcal O}\newcommand{\HH}{\mathcal H}
\newcommand{\Spf}{\operatorname{Spf}}\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Fil}{\operatorname{Fil}}\newcommand{\Fitt}{\operatorname{Fitt}}
\newcommand{\dR}{\mathrm{dR}}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\cofib}{\operatorname{cofib}}
\newcommand{\fib}{\operatorname{fib}}
\newcommand{\B}{\mathcal B}
\newcommand{\FilH}{\Fil_{\mathrm H}}

\newtheorem{main}{Theorem}

\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\newcommand{\arx}[1]{\url{https://arxiv.org/abs/#1}}
\title{Logarithmic Habiro--Hodge complexes and\\
$q$-Picard--Lefschetz monodromy for\\ nodal elliptic families over toric bases}
\author{Lucas Duchet-Annez\\[2pt]
\small EPFL, Lausanne, Switzerland\\
\small ORCID \url{https://orcid.org/0009-0000-3038-308X}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Wagner attached to smooth schemes a $q$-Hodge complex that descends
to the Habiro ring. We extend this construction across nodal
degenerations for pointed families of genus-one curves over an
\'etale chart of a toric base (Theorem~A). The result is a pair:
an unmodified complex, which gives logarithmic de~Rham cohomology
at $q=1$ and logarithmic prismatic cohomology after $p$-completion,
and its Hodge modification, which agrees with Wagner's complex on
the smooth locus. Along a node of width $m$ we then construct an
integral $q$-analogue of the Picard--Lefschetz monodromy, glued
over all primes at once: in suitable bases it is the matrix
$mE_{12}$, and at $q=1$ it is the semistable monodromy operator
(Theorem~B). Because the Habiro--Hodge construction divides the
Hodge line by $q-1$, this operator necessarily has a simple pole on
the modified lattice, and no choice of lift or regular change of
basis removes it (Theorem~C).
The matrix is the one predicted by the classical formula; the new
content is the construction of the complex across the nodes and the
integral normalization of the two generators at all primes.
\end{abstract}
\tableofcontents

\section{Introduction}

A nodal elliptic curve carries two different lines in degree one.
The loop in the dual graph supplies a class of functions, whereas
the invariant differential spans the Hodge line. Monodromy sends
the differential to a multiple of the graph class. Consequently the
operation of dividing the Hodge line by $q-1$ changes the natural
target of monodromy. We ask whether the resulting map exists over
the integral coefficient ring which compares expansions at all
roots of unity.

\paragraph{Background.}
For a smooth scheme over $\Z$, $q$-de Rham cohomology is a
deformation of de Rham cohomology in the variable $q$, whose
$p$-completions are prismatic cohomology over the $q$-de Rham prism.
Wagner [W] showed that after a small modification, which divides the
Hodge filtration by powers of $q-1$, it descends to the Habiro ring:
the ring that records compatible expansions at all roots of unity.
This modified object is the $q$-Hodge (or Habiro--Hodge) complex.
The descent requires a $q$-Hodge filtration [W, Theorem 3.11(a)];
for the smooth algebras used here one is supplied by [W, Theorem 4.11].
Habiro-type cohomology also appears in Scholze's recent approach to
a geometry over $\Spec\Z$: his lecture notes [Sch, Lecture XIII]
construct an analytic Habiro ring stack and use it as a realization
of motives. Extending Habiro-type complexes beyond the smooth case
is one natural step in that direction.
Wagner's theory is for smooth schemes. Semistable degenerations are
the next case one meets in arithmetic, for instance at the cusps of
modular curves, where the $p$-adic theory is logarithmic prismatic
cohomology [K, KY] and its semistable comparison with monodromy [DDY].

\paragraph{What this paper does.}
We work with families of genus-one curves whose fibres are smooth
or have a single node, over an \'etale chart of the toric plane
$A=\Z[R,H]$. For these families we
\begin{enumerate}
\item construct a logarithmic $q$-Hodge complex over the relative
Habiro ring, agreeing with Wagner's on the smooth locus
(Theorem~\ref{A});
\item construct, on the boundary divisor of a node of width $m$,
an integral $q$-analogue $N_q$ of the Picard--Lefschetz monodromy,
glued over all primes, which specializes at $q=1$ to the
semistable monodromy (Theorem~\ref{B});
\item prove that $N_q$ must have a pole of order exactly one on the
modified lattice, for every width (Theorem~\ref{C}).
\end{enumerate}
The proofs are additive: we construct complexes of modules and do not
treat products.

\subsection{A first example}
The whole story is visible on the boundary $S=0$ of a node with local
equation $xy=S^m$. We use the notation of \S8 and \S9 without proofs.

\emph{Classical picture.} On the nodal fibre, degree-one logarithmic
de Rham cohomology is free of rank two with basis $g,w$. Here $g$ is the
\emph{graph class}, an integral cocycle coming from the loop in the dual
graph, and $w=d\log Z$ is the invariant differential, which spans the
Hodge line $W$. Crystalline Frobenius fixes $g$ and multiplies $w$ by
$p$ modulo $g$. The logarithmic residue (the monodromy) sends
$w\mapsto mg$ and $g\mapsto 0$. In the basis $(g,w)$ it is
\[
 N=mE,\qquad E=E_{12}=\begin{pmatrix}0&1\\0&0\end{pmatrix},
\]
which is the Picard--Lefschetz formula.

\emph{$q$-deformation.} Let $t=q-1$ and let $M$ be degree-one
cohomology of our integral complex on the boundary. In \S8 we find
lifts $G$ of $g$ and $\Lambda$ of $w$ such that, at every prime $p$ at
once,
\[
 F_p(G)=G,\qquad F_p(\Lambda)\equiv[p]_q\,\Lambda \pmod G .
\]
Since $[p]_q=1+q+\dots+q^{p-1}$ equals $p$ at $q=1$, this is a
$q$-analogue of the Tate twist. Making this choice simultaneously at
all primes is the main technical point. Separately at each prime it is a
contraction argument; to glue across primes one uses the substitutions
$q\mapsto q^a$, under which the generators at the different primes are
not invariant, but become invariant after multiplication by the series
$h=\log(q)/(q-1)$.

\emph{Monodromy and the pole.} Define $T(G)=0$ and $T(\Lambda)=mG$, the
matrix $mE$ on $M$. The Habiro--Hodge construction replaces $M$ by the
lattice $M'$ with basis $(G,\Lambda/t)$: the lift of the Hodge line is divided
by $t$. Then
\[
 T(\Lambda/t)=\tfrac{m}{t}\,G\notin M',
\]
so $T$ maps $M'$ into $t^{-1}M'$ but not into $M'$. In the source frame
$(G,\Lambda/t)$ and the target frame $(G/t,\Lambda/t^2)$ its matrix is again $mE$.
This is the operator $N_q$ of Theorem~\ref{B}. Theorem~\ref{C} says that
the pole cannot be removed by changing the lift, because it is forced by
the residue moving the Hodge line off itself, a $q$-analogue of Griffiths
transversality. In \S9 we check that the same happens at widths $1$, $4$
and $5$. In particular the obstruction comes from this pole, and not from
the vanishing of $[m]_q$ at a primitive $m$-th root of unity.

\subsection{Setting and statements}
Let $A=\Z[R,H]$ with the two coordinate log generators and toric Adams operations $\psi_m$. Let $U$ be an affine \'etale $A$-algebra with the pulled-back log structure. Use the same letters for base rings in fiber products when no confusion is possible. Put $U^\circ=U[1/(RH)]$. Let $f:Y\to\Spec U$ be a projective Weierstrass curve with identity section and geometric fibers smooth or irreducible nodal, smooth over $U^\circ$, with the log smooth nodal charts of Section 2. Inversion is the Weierstrass involution. We keep $Y/U$ fixed, allowing strict \'etale base change and isomorphisms preserving the section and inversion. The construction also respects pullbacks commuting with these data when the induced maps of the coefficient prisms and filtrations are defined.

Write $t=q-1$, $D=R\Gamma_{\log\dR}(Y/U)$, $O=R\Gamma(Y,\OO_Y)$, and $L=R\Gamma(Y,\Omega^1_{\log})[-1]$. Thus $L\to D\to O$ is the Hodge triangle. We use cohomological grading. Put $V=H^1D$, $W=H^0(Y,\Omega^1_{\log})\subset V$. Tensor products, completions, fibers and limits of complexes are derived. By a filtered complex we mean a module in the filtered derived category over the filtered coefficient ring with $t$ of filtration degree one. We work additively. In particular we make no assertion of a multiplicative filtered enhancement on all animated log algebras.

Write $[a]_q=1+q+\cdots+q^{a-1}$ and $\Phi_a$ for the
$a$th cyclotomic polynomial. The operation $\psi_a$ raises each
toric coordinate to its $a$th power and fixes integers.
We write $H_{U/A}$ for the relative Habiro ring of Wagner [W, 2.7].
At order $d$ the coefficients are pulled back by $\psi_d$ and the
formal parameter becomes $q^d-1$. A completed restriction always
uses these structural maps. A complex over this ring is called
Habiro-complete if it is recovered as the derived limit of its
$(q^n-1)$-completions.

\begin{main}[Logarithmic extension]\label{A}
There is a natural map of Habiro-complete complexes of modules
$\mathcal K_{\log}\to\HH_{\log}$, perfect at each formal level.
Its completion at $t$ is
\[
 \iota: K\longrightarrow\B=t^{-1}\fib(K\to O).
\]
Here $K/t=D$, and the $p$-completion of $K$ is log prismatic
cohomology of the coefficient twist in \S3 for every prime $p$.
The complete filtration on $K$ reduces in the filtered sense to the
Hodge filtration on $D$ and has associated $q$-Hodge complex $\B$.
It extends to $\mathcal K_{\log}$ with associated divided colimit
$\HH_{\log}$. Over $U^\circ$ the formal filtered construction and
the Habiro--Hodge system agree with the completed smooth construction
of Wagner on affine intersections, the latter comparison in
$A[q]$-complexes.
\end{main}

The comparison with de Rham and prismatic cohomology uses the
\emph{unmodified} member. For example $H^2\B$ is already a divided
line. Even for a smooth family the map $\iota$ must be remembered.

Let $S$ denote either toric parameter along a nodal divisor disjoint
from the other, and suppose that the node has local equation
$xy=S^m$ up to a unit. We restrict to the reduced external divisor
$S=0$ on all coefficient charts. Put $M=H^1K$, $M'=H^1\B$ there,
and $E=E_{12}$. On an oriented splitting cover use the graph class
$g$ and the invariant differential $w$ of \S8, and their integral
lifts $G$ and $\Lambda$ constructed there.

\begin{main}[Boundary monodromy]\label{B}
There are integral maps
\[
 T:M\longrightarrow M,\qquad N_q:M'\longrightarrow t^{-1}M'
\]
agreeing over the punctured formal disk. The second map descends
on the degree-one Habiro system when the target is pulled back in
its divided frame on each chart. In bases constructed below the
two matrices in their respective frames are $mE$. The construction
is independent of orientation. On $M/tM$, $T$ induces the residue
$w\mapsto mg,\ g\mapsto0$. On a split transverse mixed-characteristic
trait with the semistable model of \S10 this is the monodromy in
$C_{\rm st}$ after rational crystalline realization.
In particular the construction applies to the widths $1,4,5$
of \S2, including primes dividing the width where such primes occur
on the boundary (at width five the prime five; the width-four boundary
lies over $\Z[1/2]$, so there no such prime occurs).
\end{main}

The shift in this statement specifies an identification on overlaps.
It does not define a common fractional submodule there. Abstractly
the shifted system is isomorphic to the original system by multiplication
by each chart's own parameter. The resulting endomorphism represents
$tT$ on the modified formal lattice.

\begin{main}[Exact pole]\label{C}
For every positive width, no pair of endomorphisms of $M,M'$
commuting with inclusion induces the specified residue on $M/tM$.
Every integral lift on $M$ has pole order exactly one on $M'$.
On a nonempty primitive overlap with positive Frobenius exponent,
no isomorphism of the two completed lattices (that is, no regular
invertible change of basis) intertwines its meromorphic matrices
without the shift.
\end{main}

Pole order here is measured over the flat boundary or in characteristic
zero. A reduction in characteristic dividing $m$ can kill the symbol.
The theorem also rules out compatible endomorphisms of complexes by
passage to cohomology. It makes no assertion about an isolated
endomorphism after the inclusion has been forgotten.

\subsection{Comparison with earlier work}

Wagner [W, Theorems A.1, 4.11 and 3.11(a)] constructs smooth
$q$-de Rham complexes, functorial filtrations under a dimension
bound and Habiro descent given such a filtration. The dimension
bound costs no primes for curves. Our use of this theory is on
the smooth open. We extend a kernel identity across the nodal
divisor and use the pointed involution to extend the derived maps.
The construction depends on the fixed toric chart. It does not
give a functor on arbitrary log rings.

Koshikawa [K] and Koshikawa--Yao [KY] supply log prismatic
cohomology, its comparisons and the Frobenius bounds at a fixed
prime. Diao--Yao [DY, Theorem 1.6] compare log $A_{\inf}$-cohomology
over a perfectoid log base under their admissible smoothness
hypotheses. Diao--Duan--Yao [DDY, Theorems 5.30 and 5.31] give
semistable comparison with coefficients and monodromy. These
comparisons supply no relative Habiro transitions.
Garoufalidis--Scholze--Wheeler--Zagier [GSWZ, Definition 1.1,
(12)--(13)] impose Frobenius compatibility on expansions for
localized number rings. Their Theorem 1 treats local rank-one
modules attached to $K_3$ classes at primes away from the specified
denominator. Here the coefficient twists are those of an \'etale
algebra over a toric polynomial ring and the gluing acts on complexes.

The nilpotent matrix in Theorem B is expected from the classical
Picard--Lefschetz formula. The point is to normalize its two lines
\emph{simultaneously} over the integers and prove that the resulting
map respects the actual primitive comparisons. A logarithmic series
will occur only in the proof of that normalization.

\paragraph{Scope.}
Only monodromy is confined to the boundary. We construct no base
connection away from $S=0$ and no specialization of the Habiro
system to an arithmetic elliptic curve. Our statements are additive:
we claim no product or $E_\infty$-structure on $\B$ and use none in
the proofs. Whether a multiplicative structure compatible with $\iota$
exists is a separate question that we do not address.

\subsection{Organization}
\begin{itemize}
\item \S2 fixes the geometric input: the families, their nodes and
log charts, and the width-five family $X_1(5)$.
\item \S\S3--7 prove Theorem~\ref{A}:
\S3 builds the integral log $q$-de Rham complex $K$ by arithmetic
fracture;
\S4 defines the $q$-Hodge filtration and complex $\B$;
\S5 computes Frobenius and its kernel;
\S6 upgrades this to equivalences of complexes on the overlaps;
\S7 glues everything over the relative Habiro ring.
\item \S\S8--10 prove Theorems~\ref{B} and~\ref{C}:
\S8 constructs the integral generators $G,\Lambda$;
\S9 constructs $N_q$, proves the pole statement and runs the three
widths;
\S10 identifies the specialization at $q=1$ with semistable
monodromy and ends with an open question about arithmetic fibres.
\end{itemize}
A reader who wants only the boundary results can read \S2, the
statements of \S\S3--7, and then \S\S8--10. A referee checklist is at
the end.

\section{The geometric base}
\emph{Summary.} We fix four one-parameter families of nodal cubics,
place them on an \'etale chart of the toric base $A=\Z[R,H]$, and
check the local facts used later: the nodes are logarithmic charts of
Cartier type (also at primes dividing the width), the Weierstrass
involution is a log automorphism, and the cohomology has the expected
ranks. The last subsection adds the width-five family coming from
$X_1(5)$. On a first reading one may take the statements on trust and
skip the proofs.

Write $h=1-Cr$, where $(D_0,C,d)=(2,16,4),(3,27,3),(4,64,2),(6,432,1)$. The family is the projective cubic with affine equation $v^2+(u+a_3)v=u^3+g$:
\[
\begin{array}{c|c|l}
D_0&a_3&g\\ \hline
2&0&(1+4u)(4r^2-r-2ru)\\
3&r&-5ru-r-7r^2\\
4&0&-r(1+4u)\\
6&0&-r
\end{array}
\]
Its discriminant is $r h^d$. At $r=0$ the invariant $c_4$ is one, and at $h=0$ it is respectively $16,9,4,1$, units on $\Spec\Z[1/C]$. Thus the discriminant consists of nodal degenerations. The substitution $r\mapsto r^m$ sends $h$ to a function taking the nonzero value $1-C^{1-m}$ at $r=1/C$ for $m>1$. It is not a map preserving the two log boundaries. Reduction modulo $p$ when $m=p$ does not repair this failure integrally.

Put $A=\Z[R,H]$ with the toric log chart and $\psi_m(R,H)=(R^m,H^m)$. Use the graph $i:r\mapsto(r,1-Cr)$. The following construction avoids assuming that an elliptic family on this graph already came from the plane.
\begin{prop}
There is an affine \'etale $A$-algebra $U$ with a lift of $i$ and a proper log smooth genus-one curve $Y/U$ restricting to the given family. Its discriminant is a unit times $RH^d$. We can omit $R=H=0$.
\end{prop}
\begin{proof}
Replace $r$ by $R$ in the cubic, add $Z$ to its constant coefficient $a_6$ and denote the discriminant by $\Delta(R,Z)$. Write $b(R)=\partial_Z\Delta(R,0)$ and $f(R)=R(1-CR)^d$. At every singular geometric fiber $b$ is a unit in the residue field. Indeed translate its node to the origin and use Weierstrass coordinates with $a_3=a_4=a_6=0$ there. Translation preserves the constant perturbation and the discriminant. Its derivative in $a_6$ is $-b_2^3$, with $b_2\ne0$ by the two distinct tangent directions, also in characteristic two. Consequently $(b,f)=(1)$ in $\Z[R]$. Choose $s,b'$ with $sb-b'f=1$. Impose one equation in a new variable $T$:
\[
             \Delta(R,sT)=RH^d(1+b'T).
\]
Its derivative in $T$ along $H=1-CR,T=0$ is one. Invert this derivative, $1+b'T$, and $H+CR$ (one on the graph). Restrict further to exclude cuspidal fibers. This last restriction may be taken principal containing the graph: the graph ideal and the ideal of the closed bad locus are comaximal. The resulting algebra is \'etale over $A$. Take the cubic with perturbation $sT$ there. At a node its \'etale local form is $xy=\epsilon R$ or $xy=\epsilon H^d$ with $\epsilon$ a unit, by the nodal smoothing parameter and the reduced discriminant in the universal Weierstrass family. Absorb the unit in one branch. The usual log node chart is the base change of $\mathbb N\to\mathbb N^2$, $1\mapsto(1,1)$, by multiplication by the width. It is integral saturated log smooth of Cartier type (the relative group is free and the saturated diagonal is stable under base change). The relative log differentials are the dualizing line. These charts and the strict smooth locus give the log curve with the marked identity section.
\end{proof}
For completely explicit choices, $b(0)=-1$ and the following entries follow by differentiating the discriminant:
\[
\begin{array}{c|rrrr}
D_0&2&3&4&6\\ \hline
b(1/C)&64&27&8&1\\
s_0&4R^2+16R-1&28R-1&72R-1&864R-1
\end{array}
\]
Then $e=1-s_0b$ is divisible by $R(1-CR)$ in $\Z[R]$. Take $s=s_0\sum_{j=0}^{d-1}e^j$ and $b'=-e^d/f$. At a prime dividing $C$ the original graph has $H=1$ in characteristic $p$. No third nodal point on that affine fiber has been invented.

\paragraph{Local coordinates at the node.}
Here is a local justification of the smoothing calculation, including
small characteristics. In an affine plane chart move the critical
point to the origin by the two partial derivatives. Their Jacobian
is invertible since the binary tangent form has distinct factors.
After a strict \'etale extension the equation minus its critical
value can be written as $a x^2+bxy+cy^2$ with coefficients in the
local ring of the plane and $a$ a unit, by choosing a nonisotropic
direction. The polynomial $aT^2+bT+c$ has distinct roots in the
residue field after splitting. Lift them by Hensel's lemma.
The resulting linear factors with variable coefficients give
\'etale coordinates since their linear parts are independent.
In the universal family the critical value has derivative one
in the constant perturbation up to sign. Its vanishing forces
the discriminant to vanish scheme-theoretically by translating
the singular section to the origin. The nonzero discriminant
derivative then makes the quotient a unit. Pulling this identity
back gives the smoothing equation used above.

\paragraph{The log involution and Cartier type.}
Work on a strict henselian node chart $xy=z^w$, where $z$ is the relevant boundary coordinate. Write $b$ for its log generator. The characteristic monoid is
\[
 Q_w=\langle b,X,Y\mid X+Y=wb\rangle .
\]
Any other base generators pass through unchanged. In coordinates $(b,X)$ its elements are the integer pairs $(a,c)$ with $a\ge w\max(0,-c)$, by reducing a word until it contains at most one of $X,Y$. In particular the monoid is saturated. The chart is integral by base change from the diagonal. The relative Frobenius on characteristic monoids is
$Q_{pw}\to Q_w$, $(a,c)\mapsto(a,pc)$. The inequality proves exactness, even when $p\mid w$. Together with the free relative group and the nodal chart criterion this verifies the Cartier-type hypothesis, also for the twisted widths.

On the smooth part of the geometric nodal cubic the group law identifies inversion with inversion on a torus, so it swaps the two points added on the normalization, also in characteristic two. Locally its pullback sends $x$ to $u y$ and $y$ to $u^{-1}x$. Indeed the normal node ring has the two vertical prime divisors, and the divisors of $x,y$ are $w$ times the respective primes. After the swap the quotient has divisor zero, hence is a unit. The product relation forces the inverse unit. Equivalently the divisorial log structure for the complement of the boundary has chart $Q_w$ (the saturated toric chart above). On log generators the map thus fixes $b$ and sends $X,Y$ to $Y+[u],X+[u^{-1}]$, where brackets denote units. It fixes $X+Y$ and gives an isomorphism of pulled-back log structures. These maps glue by the divisorial description. On the smooth locus strictness follows from pullback from the base. The construction pulls back to the formal twists.

\paragraph{Cohomology of the family.}
In these examples the nodal chart is the integral log base change of a semistable curve chart, also when the width is divisible by the residue characteristic. In particular its relative log differentials are generated at a node by $d\log x=-d\log y$, with $xy$ the smoothing monomial. The identity section is strict, and inversion extends to the log curve since it preserves the boundary and interchanges the branches. Relative duality and cohomology and base change give lines $H^0\OO,H^1\OO,H^0\Omega^1_{\log},H^1\Omega^1_{\log}$. The Hodge differential vanishes on constants and on $H^1\OO$ by duality, also seen by restriction to the dense smooth locus. Thus $H^iD$ are projective of ranks $1,2,1$ and commute with base change. These arguments apply to each of the indicated log twists.

\subsection{The width-five cusp of $X_1(5)$}
Write $S$ for the curve parameter and $t=q-1$. Use the localization
\[
 U=\Z[S,H,H^{-1},P(S)^{-1}],\qquad P(S)=S^2-11S-1,\qquad R=S
\]
of the toric plane, with its pulled-back log structure. Take the
projective closure with infinity marked of the Tate normal form
\[
 y^2+(1-S)xy-Sy=x^3-Sx^2 .
\]
Inversion replaces $y$ by $-y-(1-S)x+S$. The invariants
$b_2=1-6S+S^2$, $b_4=-S(1-S)$, $b_6=S^2$, $b_8=-S^3$ give
$\Delta=S^5P(S)$ and $c_4(0)=1$.
At zero the parametrization $x=z(z+1),\,y=zx$ is birational
with inverse $y/x$, and the branches over the node are $0,-1$.
The tangent cone is $y(y+x)$ in every characteristic.
The derivative of the discriminant in the constant term $a_6$ is
$-1$ there. Thus the nodal smoothing parameter generates the
discriminant ideal. Indeed, in a universal deformation one first
moves the critical point by the invertible Hessian of the split
quadratic part. The critical value cuts out singularity, and the
nonzero derivative shows that the discriminant cuts it out with
multiplicity one. In nodal coordinates the critical value generates
the smoothing ideal. Thus $XY=S^5$ after absorption of a unit.
The exactness calculation above applies also at five. This model
has a single component at zero. The regular transverse model has
five components.

For width one we may take $R=0$ in any of the four graph
neighborhoods, and for width four we take $H=0$ in the first.
Since $U$ inverts $H+16R$ there, this boundary lies over $\Z[1/2]$:
the width-four node has no point of residue characteristic two.
We restrict in each case to the nodal part of the indicated
divisor. The four graph equations do not require a toric operation
on their one-dimensional parameter.

\section{The integral complex and smooth comparison}
\emph{Summary.} We build the integral logarithmic $q$-de Rham complex
$K(Y/U)$ by arithmetic fracture. At each prime $p$ we take
logarithmic prismatic cohomology $P_p$ over the $q$-de Rham prism;
rationally we take the constant deformation of log de Rham cohomology.
To glue them we need one rational identification for the product
over all primes. It comes from the substitutions $q\mapsto q^a$,
which act on the $i$-th $t$-adic graded piece by $a^i$ and so pick
out the constant part canonically (Theorem~3.1). We then check that
$K$ agrees with Wagner's complex on the smooth locus.

Put $S_p=\widehat U_p[[t]]$ and $I_p=(\Phi_p(q))$. Write $\sigma_p$ for the unique Frobenius lift on $\widehat U_p$ extending the toric one, and take $\varphi_p=(\sigma_p,q\mapsto q^p)$. Its map on the two log generators is multiplication by $p$. Set
\[
 X_p=Y\times_{U,\sigma_p}\Spf(S_p/I_p),\qquad
 P_p=R\Gamma_{\Delta,\log}(X_p/S_p).
\]
The product defining $X_p$ includes the log base change. The coefficient twist is essential.

Here the prism is bounded. Indeed $\Phi_p(1+t)$ is distinguished
of degree $p-1$ and the quotient is finite free over $\widehat U_p$.
The prism relation follows from $[p]_{q^p}\equiv p\bmod [p]_q$.
The toric chart has zero logarithmic $\delta$ on its generators.
The base-changed node has width multiplied by $p$, so the verification
of Cartier type in \S2 applies to both curves. The completed
coefficient endomorphism exists by formal \'etaleness, starting
from absolute Frobenius modulo $p$.

By [KY, Theorem 2(1)--(3),(6), Proposition 5.29] we have in particular
\[
              P_p/t \simeq D^\wedge_p.                            \tag{1}
\]
Indeed, specialization to the crystalline prism gives the prismatic complex of the Frobenius base change of $Y\bmod p$. By log prism base change this is Frobenius pullback of the untwisted prismatic complex, hence log crystalline cohomology of $Y\bmod p$ by crystalline comparison. Compute it on the log smooth lift $Y$. See also [K, Theorems 5.3 and 6.3]. We use this crystalline normalization throughout. All of these identifications are natural. At fixed $p$ the map $q\mapsto q^a$ for a positive integer $a$ prime to $p$, fixing $\widehat U_p$, is a log prism automorphism. It commutes with $\varphi_p$, preserves $I_p$ (the quotient of the two generators is a unit), and acts on $X_p$ by coefficient base change. It gives a semilinear automorphism $\gamma_a$ of $P_p$ and acts as the identity in (1). The latter holds by naturality since the composite to the crystalline prism is unchanged. For example $a=3$ is allowed at two.

For the computation on a lift one may work modulo $p^r$ and use
the crystalline de Rham resolution. In a log smooth coordinate
the exactified diagonal has divided power difference coordinate
$z$, the ratio minus one for a log coordinate. The extra de Rham
direction is acyclic above constants by
$z^{[a]}dz\mapsto z^{[a+1]}$ (use $dz=(1+z)d\log(1+z)$).
The tensor product argument in charts resolves the structure
sheaf on the divided power neighborhoods of a lift. Such lift
maps exist locally by log smoothness, and their multiple intersections
use the same diagonal calculation. This proves the asserted
computation by descent, then by inverse limit. In particular
Frobenius can be evaluated on any open admitting a lift of Frobenius.

Our model for arithmetic fracture is [W, A.11--A.12]. The issue is to trivialize the rational deformation of the \emph{product} of the log complexes. A product of individual rational comparisons need not do this.

\subsection{A uniform splitting on finite jets}
Put $P=\prod_p P_p$, $P^{[n]}=P/t^n$ and $D_f=\prod_p D^\wedge_p$. Finite cones commute with products, hence $P^{[n]}=\prod_p(P_p/t^n)$. The truncation tower on $P^{[n]}$ has successive fibers $D_f t^i$, $0\le i<n$, with the symbol $t^i$ denoting a copy of the coefficient module. Rationalization in this section is always \emph{after} taking the product.

\begin{theorem}
There is a natural, truncation-compatible equivalence of $((\prod_p\widehat U_p)\otimes\Q)[t]/t^n$-complexes
\[
      (D_f\otimes\Q)[t]/t^n \ \xrightarrow{\ \sim\ }\ P^{[n]}\otimes\Q .
                                                                    \tag{2}
\]
Here and below $\otimes\Q$ means localization over $\Z$. The equivalence reduces to the inverse of (1) and is equivariant for the componentwise cyclotomic symmetries acting trivially on the constant coefficients.
\end{theorem}
\begin{proof}
First forget multiplication by $t$. Use the operator $G$ given by $\gamma_2$ at odd primes and $\gamma_3$ at two. On the $i$th graded piece it is multiplication by the pair $(2^i,3^i)$ for the odd and the two-primary factors. For $i>0$, $G-1$ is invertible there after inverting $(2^i-1)(3^i-1)$. Thus it is invertible on the fiber of $P^{[n]}\otimes\Q\to D_f\otimes\Q$. These bounds involve only the jet order. The argument would fail for arbitrary unbounded denominators in the product.

To obtain a canonical lift from the constant quotient, regard the objects as modules over the polynomial ring in $X$ acting by $G$. On the quotient $X-1$ is zero and on the positive part it is invertible. Therefore the entire derived mapping complex from the quotient to the positive part is zero, by centrality of $X-1$. The identity of the quotient has a contractibly unique equivariant lift along the projection. This also proves compatibility with all truncations and functorial maps. Commuting cyclotomic symmetries preserve the lift by the same uniqueness (or work throughout with their action retained).

Extend this constant lift by multiplication by $t$ to a truncated polynomial-linear map. Its successive graded maps are identities, so it is an equivalence. The lift does not depend on the displayed auxiliary operator: any other commuting choice with the same separation property gives a lift invariant under $G$, hence the same one. For each fixed $n$, the proof works already after inverting $\prod_{1\le i<n}(2^i-1)(3^i-1)$.
\end{proof}
In particular the argument does not divide the integral complex by the orders of the finite cyclotomic Galois groups. The weights separate on the rational overlap only.

\subsection{The integral object and its comparisons}
Define
\[
 \boxed{
 K_n(Y/U)=P^{[n]}\ \mathop{\times}^{h}_{(D_f\otimes\Q)[t]/t^n}\
                       (D\otimes\Q)[t]/t^n,\qquad
 K(Y/U)=R\!\varprojlim_n K_n(Y/U).}                                  \tag{3}
\]
The first arrow to the overlap is rationalization followed by the inverse of (2). The other is the diagonal arithmetic map. This is a definition of an integral logarithmic $q$-de Rham realization in the stated category.\begin{theorem}
The construction is functorial, derived $t$-complete, and carries natural comparisons
\[
 K/t\simeq D,\qquad K^\wedge_p\simeq P_p,\qquad
 (K\otimes\Q)^\wedge_t\simeq (D\otimes\Q)[[t]] .
\]
It is perfect over $U[[t]]$. Strict \'etale base change on the fixed log base induces completed base change on $K$. In particular the complex and its comparison maps descend for strict \'etale covers of the coefficient base.
\end{theorem}
\begin{proof}
Derived reduction from level $n$ to $j\le n$ commutes with the finite pullback in (3). For the product term use $P^{[n]}=P\otimes_{U[[t]]}U[t]/t^n$ and associativity. The polynomial terms reduce by scalar extension from constants. At $n=1$ the result is the arithmetic fracture square for $D$: the map to its proposed pullback is an equivalence rationally and modulo every prime. Indeed modulo $p$ all other completed factors have $p$ invertible and the $p$-factor recovers $D/p$. Rational and all mod-prime tests together detect equivalences. The same test of the projection to $P_p/t^n$ modulo $p$ proves the completed comparison at each $n$. After rationalization $K_n$ is the constant polynomial deformation.

The compatible reductions give the derived complete object (3) with $K/t^n=K_n$ by derived adic completeness. Equivalently one can lift finite projective complexes inductively: the reduction to $t=0$ is perfect, the thickenings are nilpotent, and over the complete noetherian ring perfect systems are effective. Passing to the limit commutes with reduction modulo $p^a$ since that reduction is a finite cone. This proves the asserted comparisons. For strict \'etale $U\to U'$ over $A$ the primed Frobenius lifts are compatible by uniqueness. The maps of all three corners give a base change morphism. Modulo $t$ it is log de Rham base change, so it is an equivalence by completeness. Ordinary faithfully flat descent of the perfect complexes at each truncation and passage to the limit give the descent assertion. The same argument applies to different strict charts presenting the same log scheme with the same lifted base maps.
\end{proof}

\subsection{Comparison on the open}
The toric Adams maps on $A$ are finite free with basis $R^iH^j$, $0\le i,j<m$, over the image of $\psi_m$. Thus $A$ is perfectly covered (W 1.22(e)) and torsion free. Every smooth affine used below has relative dimension at most one over $A$, so the factorial hypothesis in W 4.11 excludes no prime.
\begin{prop}
After completed restriction to $U^\circ$, $K$ identifies with the finite affine-cover totalization of W A.1 for $Y^\circ$ over $A$. The comparison respects the specialization, the prismatic identifications and the rational trivializations, including their $p$-adic versions.
\end{prop}
\begin{proof}
Work relatively over $A$ since $U^\circ/A$ is \'etale. Indeed its own smooth $q$-de Rham complex is $U^\circ[[t]]$ by the dimension-zero framed description. On $p$-completion the linearized relative Frobenius of the \'etale algebra is an isomorphism by W 2.7. Thus the base twist relative to $A$ identifies with the one relative to $\widehat{U^\circ}_p$. Equivalently a map to the \'etale base modulo the prism ideal lifts uniquely by formal \'etaleness on completed tests, compatibly with the unique \'etale $\delta$-structure. On the given open the log structures are trivial. Hence W A.1(b) and BS 16.18 give exactly the complexes $P_p$ there. The specialization at $t=0$ is crystalline by BS 5.2, 16.14 and the specialization of the comparison in the proof of BS 16.18.

We detail the rational compatibility because agreement modulo $t$ alone does not specify a comparison on all jets. In W A.4 and A.11 the map from the ordinary PD envelope into the rationalized, truncated $q$-PD envelope is the unique continuous extension of the map on the original presentation, which has no $q$ variable. It is fixed by $\gamma_a$. To see that the action exists on the envelope, put $c=\Phi_p(q^a)/\Phi_p(q)$. This is a unit with $c\equiv1\bmod t$. Changing the distinguished parameter from $q$ to $q^a$ replaces the operation $\phi(x)/\Phi_p(q)-\delta(x)$ by
\[
 c^{-1}\big(\phi(x)/\Phi_p(q)-\delta(x)\big)+(c^{-1}-1)\delta(x).
\]
Thus the $q$-PD ideal, which contains $t$, still satisfies BS 16.2. The other ideal and completeness conditions are unchanged. The inverse parameter change exists by formal inversion, giving inverse maps by the universal property. This action agrees with the prismatic one: the functor in BS 16.18 uses $\phi$ modulo the same ideal and commutes with the parameter change. Here and below the substitution is a change of base on the category of pairs, not a morphism fixing the original parameter. The two principal ideals $(t)$ and $(\Phi_p)$ are preserved separately. The formula for the divided power operation and its inverse therefore check all three conditions of BS 16.2. The substitution fixes the image of the parameter-free presentation and commutes with the Frobenius lift, including on the free $\delta$-generators.

\paragraph{The bound and the two totalizations.}
Use the free presentations of BS 16.10, 16.13, functorially indexed by elements if necessary. In each cosimplicial degree let $D_p^\bullet$ denote the ordinary completed envelope and $E_p^\bullet$ the $q$-envelope. At length $n$ write $N_n$ for the integer of W A.11. The actual diagram of maps before rationalizing the product is
\[
  \prod_p D_p^\bullet
  \longrightarrow \prod_p N_n^{-1}(E_p^\bullet/t^n)
  \longrightarrow \left(\prod_p E_p^\bullet/t^n\right)\otimes\Q .
\]
Here $N_n^{-1}$ in the middle denotes one denominator, not localization. Indeed the jets are $p$-torsion free by complete flatness in BS 16.10. On uncompleted divided powers the formula is $x^{[k]}\mapsto x^k/k!$ after rationalization, hence fixed for every substitution above. By W A.4, A.6 and A.11 this formula extends continuously with the stated bound. The substitution is integral and continuous on the same bounded lattice, so equality on the dense subring gives equality there. All cofaces and codegeneracies commute with these maps by functoriality. The bound is independent of cosimplicial degree and prime. This proves equivariance on complexes, including for different choices of $a$ at different primes.

For precision, take normalized cochains of these cosimplicial abelian groups. Each degree uses a finite intersection of kernels, preserved by products and by exact rational localization. The terms are ordinary modules, so there is no infinite diagonal totalization to exchange with localization. This gives the equivariant map into the rationalization of the product. By (2) its restriction to constants is the unique equivariant lift. Separately, for a finite affine cover use the finite diagram of nonempty intersections indexed by subsets, with restriction arrows. Intersections are affine by separatedness. Its limit computes the sheaf value by successive two-open descent (for the smooth complex, check descent modulo $t$ and use completeness). This finite limit commutes with the exact operations just used. Common refinements give the same comparison. Thus the two fracture squares agree.
\end{proof}

\section{The derived filtration in relative dimension one}
\emph{Summary.} A curve has only two Hodge degrees, so the whole
$q$-Hodge filtration is determined by a single derived fibre $J$ of
$K$. This gives the $q$-Hodge complex directly as $\B=t^{-1}J$,
without a general theory of animated logarithmic $q$-Hodge
filtrations.

Let $\beta$ denote $t$ placed in filtration degree one. Filtered reduction modulo $\beta$ in degree $i$ means the cofiber of $t:F^{i-1}\to F^i$, not the ordinary reduction of $F^i$. Define
\[
 J=\fib(K\longrightarrow D\longrightarrow O),\qquad
 F^iK=
 \begin{cases}
 K&i\le0,\\
 t^{i-1}J&i\ge1 .
 \end{cases}                                                       \tag{4}
\]
Powers indicate shifted lattice copies. The inclusions in degrees $i>1$ are multiplication by $t$ in the copy notation. The map $J\to K$ is the fiber map. The map $\beta:K\to J$ comes from the triangle $K\xrightarrow{t}K\to D$ by pulling back along $L\to D$, since $J=K\times_D L$. Above degree zero $\beta$ identifies successive copies. For coherent filtered-module structure use W 4.1--4.3 and Lemma 4.6 (with $n=1$) with truncation length one: in levels zero and one pull back the filtered module $D\leftarrow L$ along the constant diagram on $K$ mapping to the constant diagram on $D$. In this truncated category the degree-one coefficient acts by zero on the target modulo $\beta$. Extend by the left adjoint of W 4.2 and complete. Its upper tail is exactly the copies in (4), with the two composites at the junction given by multiplication by $t$.
\begin{theorem}
Formula (4) gives a complete filtration with perfect steps, with
\[
 (F^\bullet K)/\beta\simeq\FilH^\bullet D,\qquad
 (F^\bullet K\otimes\Q)^\wedge_t
          \simeq\Fil_{(\mathrm H,t)}^\bullet((D\otimes\Q)[[t]]) .
\]
The same combined comparison holds after $p$-completion, inversion of $p$ and $t$-completion. The associated $q$-Hodge complex is
\[
 \B=\left(\operatorname*{colim}_{i\ge0}(F^iK,\beta)\right)^\wedge_t
        \simeq t^{-1}J,\qquad
 \cofib(K\to\B)\simeq L\otimes ((t)/(t^2))^\vee .                 \tag{5}
\]
On the smooth locus this is the completed version of W 4.11 and its associated complex in W 3.5.
\end{theorem}
\begin{proof}
In degree one the cofiber of $\beta$ is $L$, by the pullback triangle; in degree zero it is $D$, and all higher such cofibers vanish. The induced map $L\to D$ is the Hodge inclusion. The upper tail is complete by $t$-completeness. The rational and local rational identifications follow by taking the same pullback in the trivialization of Section 3: the first filtered step consists of series with constant coefficient in $L$, understood as a derived fiber condition. This is the combined filtration, with compatible maps given by that one square. The colimit stabilizes at step one, with comparison from degree zero the lift of $t$. This proves (5). In W 4.1 at relative dimension one the required truncated rational comparison is just reduction modulo $t$. The construction there therefore uses exactly this square; passage from the animated input to the completed one does not change the associated complex by W 3.6. The operations used here commute with finite affine totalization since the tail stabilizes.
\end{proof}
The steps are perfect since $O$ is perfect over $U[[t]]$ via $t=0$. We assert the completed module analogues of W 3.2, not a result about animation on singular log rings. Notice that (5) uses $L$ in both cohomological degrees one and two. The middle lattice alone cannot encode it.

\section{Integral Frobenius and its Hodge kernel}
\emph{Summary.} The key input for descent is that Frobenius modulo
$\Phi_p(q)$ kills exactly the Hodge line. We prove it in two steps.
On the smooth locus it follows from Wagner's filtered Frobenius. We
then extend it across the nodes by a flatness argument, without
computing anything at the nodes directly. This is what makes Frobenius
an isomorphism on the modified complex $\B$.

Use $S=S_p$, $\varphi=\varphi_p$, $\xi=\Phi_p(q)$, $I=(\xi)$, $X=X_p$, $P=P_p$ locally in this section. Put $M_i=H^i(P_p)$ and use $\{-1\}$ for tensor with $(I/I^2)^\vee$. The map $\varphi$ is flat by finite free toric substitution and completed \'etale relative Frobenius. The following argument makes no hypothesis of ordinary reduction.
\begin{prop}
The $M_i$ are projective of ranks $1,2,1$ in degrees $0,1,2$. On complexes the linearized Frobenius satisfies
\[
 \cofib(\varphi^*P_p\xrightarrow{F_p}P_p)
       \simeq R\Gamma(X_p,\Omega^1_{\log})\{-1\}[-1].              \tag{6}
\]
It is an isomorphism on $M_0$. On $M_1,M_2$ it is injective with quotient respectively $H^0(\Omega^1_{\log})\{-1\}$ and $H^1(\Omega^1_{\log})\{-1\}$ on $X_p$, each a line over $S/I$.
\end{prop}
\begin{proof}
The log Hodge--Tate comparison [KY, Theorem 2(1)] on affines gives two rows, $\OO_X$ and $\Omega^1_{\log}\{-1\}$, where $\{-1\}$ denotes tensoring with $(I/I^2)^\vee$. The global reduction $P/I$ has locally free cohomology of ranks $1,2,1$ by duality and cohomological dimension one. Derived completeness and perfect reduction imply perfectness over $S_p$. Split off degree zero by the section. At a maximal ideal the minimal remaining complex has shape $S_p^2\to S_p$. If $J_2=\Fitt_0 H^2(P)$, then $J_2\subseteq I$ and $J_2[1/\xi]=(\varphi(J_2)S_p)[1/\xi]$ by the log Frobenius isogeny. It follows inductively that $J_2\subseteq(\Phi_{p^j}(q))$ for every $j\ge1$: the preceding containment pulls forward by $\varphi$ and one can cancel $\xi$ modulo the next factor. Indeed every such quotient is $p$-torsion-free by flatness over the cyclotomic integers, and the different factors are comaximal after inverting $p$ in these quotients. The same cancellation implies containment in every finite product of distinct factors. These products tend to zero in the $(p,t)$ topology, hence $J_2=0$. The minimal differentials vanish.

Here and in \S3 we use the following elementary completeness
argument. For a compatible tower of complexes over $B/x^n$,
$x$ regular in a complete noetherian ring $B$, reduction of its
limit by $x^r$ recovers level $r$. Indeed on the tail $n\ge r$
the cone of $x^r$ on $B/x^n$ maps to $B/x^r$ with extra kernel
in degree $-1$ identified with $x^{n-r}B/x^n$. From $n+r$ to $n$
this kernel map is zero. Tensor the triangles over the respective
levels using compatibility. The extra tower has zero derived limit,
whereas taking the two-term cone commutes with the limit.
For perfect reduction of bounded amplitude, perfectness lifts as
follows. Lift generators of the highest cohomology modulo $x$ to
the limit (the top cohomologies surject by the successive reduction
triangles), map a finite free module in that degree into the
complex and take its cone. Repeating down to the lower amplitude
bound leaves a shifted projective modulo $x$, since the last
syzygy is projective. Lift its idempotent through the nilpotent
thickenings and the corresponding map by projectivity. The cone
vanishes by completeness. This also applies to a derived complete
object by using its own reductions. In the present case $(p,t)$
and $(p,\xi)$ have the same radical, so the prismatic complex is
in particular derived $\xi$-complete.

For an affine log chart with prismatic complex $T$, KY 5.29 on log d\'ecalage identifies linearized Frobenius with $L\eta_\xi T\to T$. Its cofiber is $\Omega^1_{\log}\{-1\}[-1]$: $T/I$ has degrees zero and one, so $T$ has no higher cohomology by completeness, and the map on degree one identifies the source with $\xi H^1(T)$. Degree zero is unchanged. Reduction gives $H^1(T)/\xi=H^1(T/I)$. The bound follows by successive reductions modulo $\xi^k$, with surjections on degree one. Indeed, if $\xi x=dy$ is a boundary then $y$ already belongs to degree zero of the d\'ecalage representative. The calculation is local on the strict \'etale site. Taking sheaf cohomology and using injectivity on $H^2$ by the isogeny and freeness gives (6) and its stated consequences on cohomology.

\end{proof}
In particular $H^iK$ are projective of the same ranks, with base change. To see this, reduce to finite $t$-jets and use the flat tests of rationalization and all prime completions on the noetherian coefficient ring. These cover the spectrum, since the closed fibers at all primes are retained. The ranks and base change on the tests follow from the preceding calculation and the rational comparison. Pass to the limit. The map $H^iK\to H^iO$ is onto because reduction gives the Hodge projection. Hence $H^i\B$ is the elementary enlargement of $H^iK$ in the direction $\FilH^1 H^iD$, which is zero, $W$, or the entire line in degrees zero, one, two respectively. These modules too are projective, as is seen in adapted bases locally at $t=0$.

\begin{lemma}[Smooth primitive overlap]
On the smooth open, after inverting $p$ and completing at $\Phi_p$, the Frobenius on the original complexes extends to an equivalence
\[
                  \varphi^*\B_p \simeq \B_p,\qquad
                  \B_p=\B^\wedge_p .
\]
This is the primitive overlap of W. The analogous statement holds at order $p^j$ with iterated Frobenius.
\end{lemma}
\begin{proof}
Put $s=q^{p^j}-1$, $\pi=\Phi_{p^j}(q)$, and work on smooth affines. There is a direct argument for the divisibility needed below. In the pullback of W 3.32, filtration degree one on the twisted input maps under relative Frobenius into $\pi$ times the preceding input. This follows by composing through the lower right corner, whose map to filtration degree zero is multiplication by $\pi$. After inverting $p$ and completing at $\pi$, W 3.36 identifies that first step with the combined Hodge and $\pi$-adic step on the source. Its image modulo $\pi$ is exactly the Hodge step under the specialization of Section 3. After finite totalization this proves divisibility on lifts of $W$ and on the entire degree-two line. Thus the vanishing used in the integral kernel theorem does not depend on interchanging a completion and a filtered colimit.

We check the stronger comparison with the actual transition. In W 3.38 the arrow from the upper chart to the primitive factor at level $p^j$ has Frobenius exponent $v_p(p^j/p^j)=0$. The arrow from the upper chart to level one in W 3.41 has exponent $j$ on filtration degree zero by W 3.35. These are different arrows. W 3.36 identifies the first filtered object at the primitive factor with the pullback of the combined filtration, with $s$ a unit times $\pi$. Replacing a filtration parameter by a unit multiple rescales its $i$th divided copy by the inverse $i$th power of that unit and is the identity on the input.

\paragraph{Completion check.}
On the upper $p$-chart the colimit in W 3.42 stabilizes in this dimension. In fact W 3.33 identifies the cofiber of multiplication from step $i-1$ to step $i$ by $s$ with the $p$-completed Hodge step $i$ of the animated $q$-de Rham--Witt complex. For smooth algebras this step agrees after $p$-completion with the stupid truncation, by the induction in W 3.31. Explicitly, start with ordinary smooth de Rham after $p$-completion (W 3.47(a), proof). The animated and ordinary pullbacks of W 3.30 agree at the next exponent by W 3.26(b) for the Nygaard corner and the induction hypothesis for the two lower corners. For $i>1$ this truncation vanishes: in degree $k>1$ the ordinary forms vanish, and W 3.24 identifies the kernel of Witt Frobenius from exponent $a$ to $a-1$ with a scalar extension of $\Omega^k$. Induction from exponent zero gives vanishing of every such Witt form. Thus the transition maps from step one onwards are equivalences. The steps on this chart are already derived $(p,s)$-complete. In particular its stabilized colimit remains $p$-complete.

For clarity, if $A_i$ denotes step $i$ on the upper chart,
the assertion concerns the arrows $s:A_{i-1}\to A_i$.
The maps $A_i\to A_{i-1}$ in the decreasing filtration need
not be equivalences. The induction uses the entire filtered
pullback of W 3.30. Vanishing of associated gradeds alone would
leave a possible constant tail. At exponent zero the comparison
of steps follows also by taking the fiber of the comparison of
the full complexes with their quotients by step $i$ (the latter
have only finitely many ordinary Hodge gradeds). At higher exponent
the ordinary complex in that pullback is the complex of Witt forms
with its degree truncation. For $k>1$ its $k$th term injects into
the previous such term since the kernel in W 3.24 vanishes.
This proves the required bound even at $p=2$.

One can see the transition equivalence in W 3.43 directly from
W 3.44. At one downward step write $s=\pi s_0$ with
$s_0=q^{p^{j-1}}-1$. Apply the divided colimit and $(p,s_0)$-completion
to W 3.32. On the lower left the transition by $s$ on the rescaled
filtration is the old transition by $s_0$ in copy coordinates.
On the lower right the copies of the input have transition $s_0$,
so the completed colimit is zero. On the upper right it is zero
by the second equivalence of W 3.44 pulled back by $\varphi^{j-1}$
(a finite free substitution; the higher Nygaard filtration is
defined by exactly this pullback in W 3.20). One can also see this
vanishing without W 3.44: by W 3.20 the transition on Nygaard steps
factors as multiplication by $\pi$ into the next step followed by
$s_0$, so modulo $s_0$ the sequential colimit is zero, and
$(p,s_0)$-completion gives zero. No inversion of $2$ enters.
Hence the left vertical map is an equivalence. In undivided degree zero it is relative Frobenius.
Iterating gives the comparison to exponent zero. This argument
uses exactness of filtered colimits and derived completion, with
no exchange of an infinite colimit and a localization followed by
completion.

For $N=p$, take the colimit in the finite pullback W 3.38 and then complete at $s$. Both operations are exact. The two lower corners have $p$ invertible, so $p$-completion recovers precisely the upper chart just computed. W 3.43 with $n=1$ identifies it with the $p$-completed level-one object since $(p,s)$ and $(p,t)$ have the same radical. Only now invert $p$ and complete at $\pi$. The stabilized upper colimit commutes with this operation. By W 3.36 it gives the divided combined filtration on the primitive source, which is $(\varphi^j)^*\B_p$ there by (4)--(5). The transition respects the input maps by W 3.41--3.42 and induces iterated Frobenius off $\pi$. W 3.6 and 3.47(a) justify passing from the animated input to the completed realization. These comparisons commute with the finite affine totalization.
\end{proof}

\begin{theorem}[Integral kernel]
In $\varphi^*M_1/I$ the kernel of $F_p\bmod I$ is $W\otimes_{U,\sigma_p}S/I$ under the crystalline identification (1).
\end{theorem}
\begin{proof}
That identification applies since $\varphi(t)=t\xi$. On the primitive overlap of the smooth open, $\varphi^*H^1\B_p$ enlarges the source by dividing lifts of $W$ by $t\xi$; $t$ is a unit there. The target is unchanged. The lemma therefore says $F_p$ kills that line modulo $\xi$ on this overlap. This vanishing extends integrally. Indeed $S/I$ is $p$-torsion-free and injects into the corresponding completed smooth localization with $p$ inverted. Before inverting $p$ one checks injectivity modulo each $p^k$ by flatness of $U$ over $A$ and regularity of $RH$ on $A/p^k$; adjoining the cyclotomic integers is finite free. The argument applies to projective modules, so the restriction of $F_p\bmod I$ to the asserted line vanishes everywhere. By (6) the kernel is a line summand locally (elementary divisors $1,\xi$). The asserted line is itself a summand of the same ambient bundle, hence equals the kernel.
\end{proof}

\section{Derived overlap maps}
\emph{Summary.} Section 5 gives isomorphisms on cohomology. To glue
complexes we need equivalences of complexes, with no hidden choice of
higher homotopies. The identity section and the Weierstrass involution
split each complex into three pieces, each with cohomology in a single
degree. Between such pieces maps are determined by their effect on
cohomology, which removes the coherence problem.

\begin{theorem}
On the chart obtained from $S_p$ by first inverting $p$ and then completing at $\Phi_{p^j}(q)$, $j\ge1$, there is a canonical equivalence of complexes respecting the section, unit and inversion,
\[
                 (\varphi_p^j)^*\B_p \simeq \B_p .                 \tag{7}
\]
It extends the iterated relative Frobenius on the complement of the primitive equation. It agrees with the smooth overlap just described.
\end{theorem}
\begin{proof}
Write $\pi=\Phi_{p^j}(q)$. In the composite
$F_p\circ\varphi_p^*F_p\circ\cdots\circ(\varphi_p^{j-1})^*F_p$
only the rightmost arrow has a nonunit elementary divisor on this chart. It is $\pi$. The target enlargement is trivial since $t$ is a unit. The source enlargement in degree one divides lifts of the kernel line by $q^{p^j}-1$, a unit times $\pi$. The integral kernel theorem and flat pullback therefore give a regular isomorphism. In degree two the whole line is divided by the same element, canceling the single elementary divisor from (6). In degree zero no change is made. These extensions are unique on the modules by regularity of $\pi$.

An argument on cohomology alone would leave a coherence issue. Work with the summand given by the unit and its section retraction, and its complementary fiber. These maps exist on (4) and (5) by functoriality, using the base complex with trivial positive Hodge filtration. The first summand accounts for degree zero. On the complement take the two idempotents $(1\pm[-1]^*)/2$. This uses only the overlap after $p$ has been inverted, including at $p=2$. Inversion acts as minus one on degree one and plus one on degree two at $t=0$ by genus-one duality and the invariant differential. On the original modules over $S_p[1/2]$ these signs follow already over $S_p$: an involution congruent to $\epsilon$ modulo $t$, $\epsilon=\pm1$, satisfies $(T-\epsilon)(T+\epsilon)=0$. Over $\widehat U_p[1/p][[t]]$ the second factor is invertible. The map into this power series ring is injective by $p$-flatness, so $T=\epsilon$ integrally. The signs persist on the enlargements by inclusion after inverting $t$.

More explicitly, a retracted unit in the stable category gives
the direct sum of the coefficient object and the fiber of the
retraction, naturally for maps of retract diagrams. The involution
acts on that fiber. Over the overlap ring $T$ one has
$T[C_2]=T\times T$ via the two signs. Thus the split category
can be modeled by a product of module categories even for coherent
actions. On degree one at $t=0$ the two Hodge subquotients have
sign $-1$, by inversion on invariant forms and duality on functions.
If the extension has an off-diagonal entry, squaring the involution
kills twice that entry, hence it vanishes by flatness over $\Z$.
The trace line has sign $+1$. This verifies the initial signs
without reducing the sign projectors in characteristic two.

Each of the three distinguished summands now has cohomology in just one degree. In the category with the specified splittings, maps respecting them are maps on the three individual summands. Between objects concentrated in the same degree their mapping spaces are discrete. Thus the three extensions determine the derived comparison with no choice of higher homotopies in this category. This also proves agreement with the smooth comparison, which respects these symmetries by functoriality. The argument does not assert such uniqueness for arbitrary maps of complexes or for higher-genus curves without the involution.
\end{proof}

\section{Passage to the full relative Habiro ring}
\emph{Summary.} The Habiro ring sees all roots of unity at once. We
glue the local equivalences of Section 6 over all levels by arithmetic
fracture, one finite truncation at a time, using the relative Habiro
ring of [W]. This produces the Habiro complex $\HH_{\log}$, recovers
$K$ from it, and completes the proof of Theorem~\ref{A}.

We give the patching at the level of complexes of modules. This passage uses the coefficient ring $H_{U/A}$ of W 2.7, not the ordinary cyclotomic completion of $U[q]$. Write $U_d=U\otimes_{A,\psi_d}A$ and $H_m=H_{U/A,m}$. In pullbacks by $\psi_d$ the variable $q$ goes to $q^d$. For $d=p^je$, $p\nmid e$, the completed relative Frobenius identifies the $p$-completed coefficient algebra $U_d$ with that for $U_e$ using $\sigma_p^j$ on the original $U$ (W 2.7). The substitution on the formal variable in (7) must still be made.

\begin{theorem}
There are perfect complexes $\HH_m$ on the formal levels $H_m$, compatible by completed restriction for $n\mid m$. Their limit $\HH_{\log}$ is a module over $H_{U/A}$ in the derived Habiro-complete category. Its completion at $q^m-1$ is $\HH_m$ and $\HH_1=\B$. On $U^\circ$ the resulting system agrees as an $A[q]$-complex with the finite affine-cover totalizations of W 3.45 with the filtrations of W 4.11.
\end{theorem}
\begin{proof}
Choose an auxiliary positive integer $N$ divisible by $m$. Use the following arithmetic fracture data.
\begin{enumerate}
\item Away from $N$ take $\psi_d^*\B$ on the $\Phi_d$-completion over $U_d[1/N]$ for every $d\mid m$.
\item At $p\mid N$ and $e\mid m$ prime to $p$, take $\psi_e^*\B_p$ on the $(p,\Phi_e)$-completion over $U_e$. For all $p^je\mid m$ the $(p,\Phi_{p^je})$-topology is the same as the $(p,\Phi_e)$-topology.
\item On the intersection of order $d=p^je$, first invert $p$ on the preceding $p$-chart and then complete at $\Phi_d$. Use the completed comparison from (3) and pull back (7) by $\psi_e$. When $j=0$ use just the completed comparison. Indeed the source is the $\psi_e$ pullback of $(\varphi_p^j)^*\B_p$. In the factorization of $\Phi_{p^j}(q^e)$ for $j>0$, only $\Phi_{p^je}(q)$ survives as a nonunit on the indicated chart, since the other prime-to-$p$ orders are different.
\end{enumerate}
\paragraph{Linearity on the relative coefficient ring.}
Denote the ring of the intersection in item 3 by
\[
 T=\left((U_e[q]^\wedge_{(p,\Phi_e)})[1/p]\right)^\wedge_{\Phi_d}.
\]
The two coefficient charts are identified there by the composite of the $j$ edges of W 2.7. On $p$-completed coefficients it is
\[
  \theta_{j,e}\colon\widehat{U_d}_p\longrightarrow\widehat{U_e}_p,\qquad
     u\otimes a\longmapsto\sigma_p^j(u)\otimes a .
\]
Indeed for $b\in A$ the tensor relation on the right uses
$\psi_e(\psi_{p^j}(b))=\psi_d(b)$. Each edge is an isomorphism by completed relative Frobenius for the \'etale algebra. The chart identification fixes the external variable $q$. In contrast, the two structural maps from $S_p$ to $T$ are
\[
  \alpha(u)=\sigma_p^j(u)\otimes1,\quad \alpha(q)=q^d,\qquad
  \rho(u)=u\otimes1,\quad \rho(q)=q^e .
\]
They are first defined on the integral completed chart, where $q^e-1$ is topologically nilpotent. Thus $\alpha=\rho\varphi_p^j$. The comparison is precisely
\[
 T\otimes_{S_p,\alpha}\B_p
  \simeq T\otimes_{S_p,\rho}(\varphi_p^j)^*\B_p
  \xrightarrow{\ (7)\ }T\otimes_{S_p,\rho}\B_p
\]
with completed scalar extension understood. This is $T$-linear because the three summands in Section 6 and their maps are taken over the overlap ring. Restriction along $H_m\to T$ gives $H_m$-linearity. The $\theta$'s compose by iteration. No Frobenius lift on the uncompleted $U$ is used. This verifies the coefficient action on our gluing diagram. The comparison to W as stated above forgets to $A[q]$ and does not require identifying an independently specified enhanced action on W's functor.

\paragraph{Effective arithmetic patching.}
Fix $k$ and put $B=H_m/(q^m-1)^k$. By W 2.9 and uniqueness of \'etale deformations this is an \'etale
algebra over $A[q]/(q^m-1)^k$, hence noetherian and flat over $\Z$.
Take $N>1$, adding an auxiliary prime if necessary. Let
$B'=B[1/N]$, $\widehat B=\prod_{p\mid N}\widehat B_p$ and
$B''=\widehat B[1/N]$. Over $B'$ the factors separate since the
roots of $q^m-1$ are distinct in every remaining characteristic.
Over $\widehat B_p$ the factors with the same prime-to-$p$ order
stay together, since modulo $p$ the polynomial is a power of
$q^{m/p^{v_p(m)}}-1$. Over $B''$ they separate again.
By W 2.4, 2.5 and 2.7 the three terms are precisely the coefficient
charts above at this truncation. In particular the overlap uses
localization of a completed ring, with no bound on denominators
across different $k$.

We include the module argument to retain control of the derived
comparison. Suppose finite projectives $P'$ on $B'$ and $Q$ on
$\widehat B$ are identified over $B''$, with common value $V$.
Form the kernel $P$ of
\[
 P'\oplus Q\longrightarrow V,\qquad (x,y)\longmapsto x-y.
\]
The arrow is surjective. Indeed $B'$ has dense image in $B''$
for the topology with neighborhoods $N^r\widehat B$, by clearing
a denominator and approximating in $\widehat B$. Applying this
to a finite set of generators of $P'$ gives density in $V$ for
the lattice $Q$ (each generator lies in some $N^{-a}Q$).
Projection embeds $P$ in $P'$ since $N$ is regular on $Q$.
Embed $P'$ as a summand of $(B')^h$. The image of $Q$ in
$(B'')^h$ lies in $N^{-a}\widehat B^h$ for some $a$.
The inverse image of $N^{-a}\widehat B$ in $B'$ is $N^{-a}B$,
by $B/N^r=\widehat B/N^r$ and regularity. Thus $P$ is finite
by noetherianity. This proof allows components on which $N$
is a unit.

After inverting $N$ the kernel is $P'$. Modulo $N^r$ the exact
sequence gives $P/N^rP=Q/N^rQ$, since $N$ acts invertibly on
$V$ and $P'$. Thus $\widehat B\otimes_B P=Q$ by finiteness.
The pair $B',\widehat B$ is faithfully flat as a cover (flatness
of noetherian completion and coverage of the closed fiber).
Consequently $P$ is projective.

Now take the homotopy fiber of the difference of the two chart
complexes over their common restriction, using the specified
equivalence. Their cohomologies are finite projectives, also
after truncation by scalar extension. The surjectivity just proved
makes the long exact sequence identify each cohomology of the
fiber with the patched projective. The projections are therefore
equivalences after the indicated base changes and retain the
specified homotopy on the intersection. A bounded complex with
projective cohomology is perfect here, as one sees by splitting
its truncation triangles. Reduction in $k$ preserves the finite
fiber and the coefficient charts, hence gives the same diagram
at the smaller truncation. The completeness argument of \S5
produces the perfect formal object, with projective cohomology
by lifting idempotents and using the surjective towers.

Adding an auxiliary prime away from $m$ inserts only a completion with its given comparison and leaves the patched object unchanged. For $n\mid m$ use the same $N$. Completing at $q^n-1$ retains the indices dividing $n$, with the same maps on their overlaps. On each $p$-chart the complex depends on $e$ rather than the largest exponent of $p$ at the level. These identifications are restrictions of the same diagrams, so compose. One may take the inverse limit on the factorial tower and recover any finite level by completion. Explicitly, reduction modulo $(q^m-1)^k$ commutes with the limit as a finite cone over $A[q]$. The reductions on the cofinal multiples of $m$ are constant by the restriction just proved. Passing through $k$ recovers $\HH_m$. Derived Habiro completeness follows from W B.2, and the compatible scalar actions give the action of $\lim_m H_m$.

For the smooth comparison at order $d=p^je$ inside level $m$
there is one index issue. Write $a=v_p(m)$. The upper chart in
W 3.38(c) starts at exponent $a$. Restrict first to level $d$
using W 3.41. On the away and common factors it is projection,
and on the retained upper factor it makes $a-j$ transitions.
These are equivalences after division and completed restriction
by the preceding calculation. The chart at level $d$ now has
exponent $j$ and its map to the common factor has exponent zero.
The remaining $j$ transitions identify it with the lower chart
as in \S5. Thus the overlap is exactly (7) pulled back by
$\psi_e$. This also explains why using $a$ in place of $j$
in the overlap would compute a different map.
For the smooth comparison, W 3.38 and 3.42 give precisely item 1 by the prime-to-level decomposition and W 3.6. Item 2 is the prime-to-$p$ pullback of level one by W 3.43, using the equality of radicals on the $p$-complete level. The overlap in item 3 is the iterated map of W 3.35 and 3.41 after taking the $q$-Hodge complex, as in the smooth primitive lemma. W 3.45 takes their limit. Thus (7) identifies the gluing diagrams, not just their special fibers.\end{proof}

\paragraph{The modification law.}
Keep also the unmodified complexes. On a retained $p,e$ chart a drop in level from exponent $a=v_p(m)$ to $b=v_p(n)$ acts by
\[
  \psi_e^*(\varphi_p^a)^*P_p\ \longrightarrow\
  \psi_e^*(\varphi_p^b)^*P_p,\qquad
                   \psi_e^*(\varphi_p^b)^*F_p^{[a-b]} ,
\]
where the bracket denotes successive semilinear composition. In degrees one and two its cokernel is filtered by the pulled-back lines of (6), supported at $\Phi_{p^j e}$ for $b<j\le a$. Successive restrictions concatenate the same chain. At $m=p\ell$ for distinct primes, both paths to level one give $F_p$ on the $p$-chart, $F_\ell$ on the $\ell$-chart and the identity on the retained away-from-$p\ell$ factor. This is the restriction law of W 3.15--3.16 in the smooth case. The modifications are additional comparison data. The completed restrictions of $\HH_{\log}$ itself are equivalences.
\subsection{Recovering the filtered complex over the Habiro base}
Write $\mathbf H=H_{U/A}$ here for the relative ring and put $L'=L\otimes_U((t)/(t^2))^\vee$, using the conormal of the formal disk. The map $\mathbf H\to H_1=U[[t]]$ gives $L'$ an $\mathbf H$-action through $U$. Define
\[
   \mathcal K_{\log}=
      \fib\big(\HH_{\log}\longrightarrow\HH_1=\B
                                  \longrightarrow L'\big),         \tag{8}
\]
where the last map is (5). Both $\HH_{\log}$ and $L'$ are derived Habiro-complete, the latter already being killed by $t$. Hence their fiber is Habiro-complete. Completing (8) at $t$ gives $K$ by (5); away from $t$ the arrow $\mathcal K_{\log}\to\HH_{\log}$ is an equivalence. In particular (8) is an additive Habiro descent of the original complex.
There is a corresponding filtration on (8). Map $\mathcal K_{\log}$ to its $t$-completion and pull back $F^iK\to K$ along this map, in the filtered module category with the constant filtration on both unfiltered terms. Explicitly put
\[
       \mathcal F^i=\mathcal K_{\log}\times_K F^iK .
\]
This has degree zero $\mathcal K_{\log}$. Completing each step at $t$ recovers (4), since completion is exact. Each step is Habiro-complete. Moreover the natural map $\mathcal K_{\log}\to\HH_{\log}$ identifies $\mathcal K_{\log}$ with the pullback of $K\to\B$ along $\HH_{\log}\to\B$, by (8). Thus for $i\ge1$ we may equally write $\mathcal F^i=\HH_{\log}\times_{\B} F^iK$, using the composite $F^iK\to K\to\B$. In the description (4)--(5) this composite is multiplication by $t^i$ on a copy of $\B$. The square comparing $t^i$ on $\HH_{\log}$ and on $\B$ is cartesian: its cofiber map is the equivalence modulo $t^i$ supplied by completion. Hence $\mathcal F^i$ is a copy of $\HH_{\log}$ labeled $t^i$ for every $i\ge1$, with the positive $\beta$-transitions identified with identities. The associated colimit over $\beta$ therefore recovers $\HH_{\log}$ before further $t$-completion. The maps are the scalar maps just described, so these identifications respect restriction in the tower.

One must distinguish the two topologies. The filtration on the full ring need not be complete in the direction of increasing filtration degree. Its $t$-completion is the complete filtered object of Section 4. In particular no single $t$-adic argument on the global ring replaces the primitive overlap calculation.

This proves Theorem~\ref{A}.

\section{Two generators on the boundary}
\emph{Summary.} From here on we restrict to the boundary divisor of a
node. We first recall the classical computation: Frobenius and the
residue on the graph class $g$ and the differential $w$. We then lift
them to generators $G$ and $\Lambda$ of the integral module, normalized
simultaneously at all primes. This normalization is the main new input
for Theorem~\ref{B}.

We give the argument for a split oriented nodal genus-one cubic
of width $m$. All coefficient modules below are restricted to the
boundary. Work locally if necessary. Write $D$ for the log de Rham
complex and $V=H^1D$. Normalize the smooth torus coordinate $Z$
by the two branches and the identity. Let $w=d\log Z$ and let $g$
be the graph class with sign fixed below. More explicitly the
normalization sequence for functions has quotient the difference of
the two branch values at the node. Its boundary applied to $1$
generates $H^1\OO$. It lifts to $V$ by the same construction with
locally constant integer functions in the strict \'etale topology.
Indeed the sequence for constant functions on the curve, its
normalization and the node is exact on geometric stalks (two copies
over the node). Map the resulting constant cocycle to degree zero
of the relative de Rham complex. Its image in $H^1\OO$ is the
generator just described. Thus $g,w$ form a basis, with $W$ spanned
by $w$. Reversing orientation negates both.

We specify the base of this calculation carefully. Put $B_0=U/(S)$
on the nodal locus, retaining the log generator mapping to zero.
This is flat over $\Z$ since it is \'etale over the remaining
coordinate ring. We allow strict \'etale localization to order the
branches. The normalization is then a projective line locally on
the base, with three disjoint sections, the two branches and the
identity. Sending them to $0,\infty,1$ trivializes it uniquely, so
the torus coordinate is defined throughout the ordered chart.
The completed Frobenius preserves $(S)$ and extends uniquely on
the ordering cover, by lifting absolute Frobenius. In particular
it preserves each labeled section in the relative Frobenius
identification.

Reduction by $S$ commutes with the products and fibers of (3)
because it is a single cone. On a structural pullback with
$S\mapsto S^d$ we impose $S=0$ in the target ring, not merely
$S^d=0$. Both coefficient homomorphisms in \S7 therefore factor
on the boundary. The log prism with this zero chart still has
integral monoid and the same distinguished polynomial. Base change
[KY, Theorem 2(2)] identifies its realization with the restriction
of $P_p$. In (6) the quotient lines are flat over the coefficient
base, so restriction introduces no extra kernel. This observation
also follows by pulling back the local elementary divisors.
We use the letters $M,M',E$ as in the introduction.

\begin{prop}[Classical normalization]
The semilinear crystalline Frobenius fixes $g$ and acts by $p$
on the class of $w$ modulo $g$. With the graph sign for which
the branch discrepancy of the lift below is positive, the logarithmic
residue sends $w$ to $mg$ and $g$ to zero.
\end{prop}
\begin{proof}
Use the natural crystalline specialization (1), including its
Frobenius (crystalline base change and comparison of [KY], Theorem 2).
The graph cocycle consists of integers. It gives the same cocycle
of sections of the crystalline structure sheaf on the lifted strict
\'etale cover, since \'etale maps lift uniquely through nilpotent
thickenings. Frobenius pulls it to itself, preserving the ordered
branches. For the quotient restrict to the smooth torus and take the
constant Laurent coefficient in front of $d\log Z$. This kills
exact differentials even on $p$-adically completed Laurent series,
kills $g$, and takes $w$ to $1$. On that open $Z\mapsto Z^p$ lifts
Frobenius, giving the factor $p$. No lift on the whole cubic is needed.

For the residue take the connecting map for adjoining the base
form $d\log S$ relative to the other base coordinates. Constant
cocycles lift unchanged. On the normalized branches use $Z,Z^{-1}$
as local parameters. They can be used as the restrictions of the two
node coordinates after unit changes, so their log relation has right
side $m\,d\log S+d\log c$ for a unit $c$. On the boundary the
coordinates may be chosen with $c$ constant along the fibre:
prescribe the unit multiplying the first coordinate on its nonzero
branch and the reciprocal correction on the other branch, choosing
the common product by matching the two values at the node. The
normalization description of functions glues these units. Thus
$d\log c$ is zero relative to the remaining base. Lift $w$ by
$d\log X$ at the node and by $d\log Z$ on the torus. On the two
punctured branches the differences are zero and $m\,d\log S$,
since $d\log X=m\,d\log S-d\log Y$. Their difference is the
graph cocycle multiplied by $m$, with the ordering giving the specified
sign. This computes the log residue on the lift, equivalently
the base log coefficient of the crystalline connection. The same
calculation on a cycle adds the contributions of its edges.
\end{proof}

\subsection{An integral normalization at all primes}

\begin{prop}[Integral generators]
There is a lift $G$ of $g$ in $M$ and a generator $\Lambda$ of $M/(G)$
lifting the class of $w$ such that at every $p$
\[
 F_p(\varphi_p^*G)=G,\qquad
 \overline F_p(\varphi_p^*\Lambda)=[p]_q \Lambda .
\]
These statements refer to the unmodified lattice.
\end{prop}
\begin{proof}
First work over the $p$-complete boundary ring with formal variable
$t$, and use $F$ for the semilinear action. Equation (6) and projectivity
survive restriction since the cyclotomic divisor remains regular.

Write $B_p=\widehat{B_0}_p[[t]]$, $\mathfrak a=(p,t)$ and
$M_p=B_p\otimes M$, using the structural map of the formal disk.
In the following computation $F(ax)=\varphi_p(a)F(x)$.
For $x\in\mathfrak a^r$, $r\ge1$, the binomial expansion gives
$(1+x)^p-1\in\mathfrak a^{r+1}$, since the linear term
is $px$ and all higher powers have degree at least $2r$.
Hence $\varphi_p^n(t)\in\mathfrak a^{n+1}$, including for $p=2$.
If $x_0$ lifts $g$, then $F(x_0)-x_0\in tM_p$, so
\[
 F^{n+1}(x_0)-F^n(x_0)
       = F^n(F(x_0)-x_0)\in\varphi_p^n(t)M_p.
\]
Completeness gives a fixed limit $G_p$ by continuity. The same
estimate applied to the difference of two lifts proves uniqueness.
Choose any lift $y$ of $w$. The pair $(G_p,y)$ is a basis because
it is one modulo $t$ and $t$ lies in the Jacobson radical.
The linearization now has first column $(1,0)^t$. Its determinant
generates $(\xi)$ by (6), and $\xi$ is regular. Thus
$\bar F(\bar y)=\xi b\bar y$ on the quotient for a unit $b$.
At $t=0$ this gives $pb(0)=p$, so $b(0)=1$ by flatness.
Division on the quotient defines an integral semilinear operator
$\bar F/\xi$. The same difference estimate with $\bar y$ gives
its unique fixed lift $\Lambda_p$.

We check arithmetic fracture, since separate $p$-adic bases alone
would not give the asserted generators. For $\gamma_a:q\mapsto q^a$,
$(a,p)=1$, \S3 gives commutation with $F$ and identity at $t=0$.
Uniqueness fixes $G_p$. If $\gamma_a \Lambda_p=b_a \Lambda_p$, then
\[
 \varphi_p(b_a)/b_a=\gamma_a(\xi)/\xi
 =\varphi_p([a]_q)/[a]_q,\qquad b_a(0)=1 .
\]
Consequently $b_a=[a]_q/a$ by the same contraction on units.
In rational jets $h=\log(1+t)/t$ has
$\gamma_a(h)=ah/[a]_q$, so $h\Lambda_p$ is invariant.

Indeed the quotient of $b_a$ by $[a]_q/a$ is fixed by
$\varphi_p$ and belongs to $1+tB_p$. Its difference from one is
in every $\varphi_p^n(t)B_p$, hence zero. The formula for $h$
is an identity of truncated rational series, using
$\log((1+t)^a)=a\log(1+t)$.

We now descend the vectors, in order. Fix $r>0$ and use the
coefficient square of (3) modulo $t^r$ on the boundary. The
product of the $G_p$ gives a single integral element of the
product module. It is fixed by the operator used in (2).
In the rationalized product the fixed lift of a given constant
is unique, since on the positive part the operator minus one
is invertible. Therefore this element agrees with the image of
$g$ from the rational corner. The equalizer gives $G_r$ over
$B_0[t]/t^r$. To see the equalizer assertion explicitly, tensor
the ordinary arithmetic square for $B_0[t]/t^r$ with the finite
projective $M/t^r$. The scalar difference map is onto, since for
a denominator $n$ one may lift the finitely many residues at
$p\mid n$ simultaneously modulo $n$ by the Chinese remainder
theorem. Its kernel is the original ring by reduction modulo
$n$. Finite projectivity commutes with all the products involved,
and (2)--(3) give exactly these base change identifications.
The $G_r$ agree under truncation, so give $G$. Choose a lift of
$w$ over the integral ring. Together with $G$ it is a basis by
reduction, so $M/(G)$ is projective and the same square applies.

On its rational overlap the tuple $h\Lambda_p$ has a common denominator
at this jet order. The inverse series $h^{-1}$ has this property
as well, by finite geometric inversion of $1+(h-1)$. The tuple
is fixed and reduces to $\bar w$, so corresponds to the constant
$\bar w$ in the quotient of (2). Equivalently, glue the integral
tuple $(\Lambda_p)_p$ to $h^{-1}\bar w$ in the rational corner.
The resulting compatible generators have limit $\Lambda$, a basis by
reduction modulo $t$. This argument uses no evaluation of the
logarithm at a primitive root. The equalizers also show functoriality under ordered chart changes.
\end{proof}

\section{The shifted operator and the pole}
\emph{Summary.} We define $T$ by $\Lambda\mapsto mG$, check that it is
compatible with every gluing map once the target is shifted by
$t^{-1}$ (Theorem~\ref{B}), and prove that no lift avoids the pole
(Theorem~\ref{C}). The last subsection carries out the computation at
widths $5$, $4$ and $1$. It shows that the obstruction is the pole
and not the vanishing of $[5]_q$ at $\zeta_5$.

\paragraph{Target convention.}
Restrict to the external boundary $S=0$ on every chart.
Put $M=H^1K$, $M'=H^1\B$, $E=E_{12}$.
We seek $T:M\to M$ inducing $T:M'\to t^{-1}M'$ by the
same map after localization. In the target frame obtained by dividing
the source frame by $t$, the matrix is
\[
 \Theta=[tT]_{M'} .
\]
Pull back this pair of frames on each structural chart of \S7.
Write $C_{j,e}$ for (7) on degree one after pullback by $\psi_e$
at order $d=p^je$, taking the arithmetic identification for $j=0$.
The comparison on the shifted copies sends $x/(q^d-1)$ to
$C_{j,e}x/(q^e-1)$. In these frames the required equation is
\begin{equation}
 \Theta_{p,e} C_{j,e}=C_{j,e} \Theta_d . \tag{9}
\end{equation}
Equivalently, writing $T$ in the undivided target frame on the
punctured overlap, it is
\begin{equation}
 T_{p,e} C_{j,e}=\frac{q^d-1}{q^e-1} C_{j,e}T_d . \tag{10}
\end{equation}
The quotient in (10) need not be a unit. It expresses an isomorphism
of the two \emph{shifted copies} only in their respective divided
frames. Using the same external denominator on both sides and
requiring ordinary conjugacy of the $T$'s is a different test, also
decided below.
Define $T$ by the composite
\[
 M\longrightarrow M/(G)\xrightarrow{\,\Lambda\mapsto mG\,}(G)
 \longrightarrow M .
\]
It is zero in degrees zero and two. Choose a representative $l$ of
$\Lambda$ reducing to $w$, subtracting a multiple of $G$ if necessary.
In $(G,l)$ the matrix is $mE$. In $(G,l/t)$ it is $mE/t$,
so in the shifted target frame $\Theta=mE$. This also proves compatibility
with $\iota$ inside the localized module. The width is forced by
the residue once the oriented integral generators are fixed.
The overlap equation alone does not fix a scalar. Our choice is
the constant multiplier $m$ in the constructed generators.

\begin{prop}[Compatibility on the completed overlaps]
The operator $N_q$ induced by $T$ satisfies (9) at every level.
On the unmodified prime chart it satisfies
$T F_p=[p]_q F_p\varphi_p^*T$ in linearized notation.
\end{prop}
\begin{proof}
Write $u=q^d-1$, $v=q^e-1$. Use the actual intersection ring
of \S7, restricted to the external boundary, first inverting
$p$ and then completing at $\Phi_d$. The source coefficients use
$\sigma_p^j$ and the target coefficients the original inclusion,
both after $\psi_e$. The external $q$ is fixed. For $j>0$ the
unmodified iterated Frobenius and its modification in the two
adapted bases are
\[
 F^{[j]}=\begin{pmatrix}1&k\\0&u/v\end{pmatrix},\qquad
 C_{j,e}=\begin{pmatrix}1&0\\0&v\end{pmatrix}
 F^{[j]}\begin{pmatrix}1&0\\0&1/u\end{pmatrix}
 =\begin{pmatrix}1&k/u\\0&1\end{pmatrix}.
\]
Indeed the lower factor telescopes from the preceding proposition.
The rightmost Frobenius factor kills the source Hodge line modulo
$\Phi_d$ by the integral kernel theorem. Thus $u$ divides $k$ on the overlap,
as also follows directly from (7). No division of a nondivisible
entry is used.

Since $C_{j,e}=1+(k/u)E$ and $E^2=0$, both products in (9)
equal $mE$. The case $j=0$ uses identical parameters and the
arithmetic identification, hence the identity matrix for matching
representatives. The unmodified identity follows directly by
multiplying the triangular matrix for $j=e=1$ by $E$ on either
side, using $u/v=[p]_q$. These identities hold over the full
rings. Under composition the upper entries add and the ratios
telescope. The restrictions of \S7 therefore retain the same
map. Equivalently one can patch the degree-one modules and the
maps at each truncation by the kernel construction there, in
divided frames, then pass to the limit.

Changing $l$ amounts to adding $taG$, since $l$ must reduce
to $w$. In the modified basis this gives another upper unipotent
change and preserves $E$. Reversing the orientation negates
$g,w$ and hence $G,\Lambda$ by their constructions. This proves descent
from the ordering cover. At each finite formal level the resulting
degree-one map also specifies a morphism in the ordinary derived
category with zero components in degrees zero and two. Indeed the
finite projective cohomologies split, and positive Ext groups
between them vanish. The assertion of Theorem~\ref{B} concerns
the degree-one system, so requires no integral choice of a coherent
splitting of the entire tower.
\end{proof}

\subsection{The obstruction on the formal disk}

\begin{proof}[Proof of Theorem~\ref{C}]
For any lift $T_0$ of the residue on $M$, write its matrices in
the two bases of the preceding construction. They are
\[
 [T_0]_M=\begin{pmatrix}a&b\\ c&d\end{pmatrix},\qquad
 [T_0]_{M'}=\begin{pmatrix}a&b/t\\tc&d\end{pmatrix},
 \qquad b(0)=m.
\]
The second is forced after inverting $t$ by compatibility with
$\iota$. Its upper entry has exact order $-1$ since $m$ is
nonzero in the flat boundary ring. All other entries are regular.
Thus every lift lands in the simple shift and none preserves $M'$.
Intrinsically there is an exact sequence
\[
 0\longrightarrow V/W\longrightarrow M'/tM'
 \xrightarrow{\ t\ } W\longrightarrow0 .
\]
Indeed the last map multiplies by $t$ and reduces in $M$,
and its kernel is $M/tM'$. The symbol of $tT_0$ factors through
this surjection, the residue $W\to V/W$, and the displayed
injection. This description is independent of every lift.

On a primitive overlap with $j>0$, $u$ cuts out the primitive
divisor simply and $v$ is a unit. The target meromorphic matrix
is regular there. On the source the only polar entry is
$b(u)/u$, with the coefficient pullback understood. Consequently
\[
 u\big((T_0)_{p,e} C_{j,e}-C_{j,e}(T_0)_d\big)
        \bmod\Phi_d=-m\overline C_{j,e}E\ne0 .
\]
Here the residue ring contains $\Q$ and $\overline C_{j,e}$
is invertible. The same computation applies to any regular
invertible comparison in place of $C_{j,e}$. This proves the claimed
failure independently of the higher entries of the lift.

The regularity of the conjugator is necessary. Over the punctured
ring, $C_*=\operatorname{diag}(u/v,1)$ is invertible and
$(mE/v)C_*=C_*(mE/u)=mE/v$. Its determinant vanishes along the
divisor, so it is not an isomorphism of the completed lattices.
\end{proof}

\subsection{Three widths}

At $p=5$ the two other discriminant roots collide:
$\operatorname{disc}(P)=125$ and $P(S)\equiv(S-3)^2\bmod 5$.
Our localization excludes this point before completion and retains
the entire boundary since $P(0)=-1$. On the $(j,e)=(1,1)$ edge
the other coefficient chart inverts $P(S^5)$, congruent to
$P(S)^5$ modulo five and again equal to $-1$ at zero.
Thus both sides of the calculation are restricted to the split
width-five cusp. There the equation reads
\[
 u=t\Phi_5,\quad v=t,\qquad
 5E\begin{pmatrix}1&k/(t\Phi_5)\\0&1\end{pmatrix}
 =\begin{pmatrix}1&k/(t\Phi_5)\\0&1\end{pmatrix}5E=5E .
\]
At $p\ne5$, $(j,e)=(0,5)$, both parameters are $q^5-1$.
The completed arithmetic identification carries our chosen
generators and representative to their completions, so $C_{0,5}=1$
in matching bases and the equation is $5E=5E$.

This verifies the shifted formula at the fifth root on both
types of chart. For ordinary conjugacy the preceding principal
part is $-5\overline C E$ on the first chart.
For the $D_0=2$ family the graph discriminant is
$r(1-16r)^4$, with $c_4=16$ at $r=1/16$. Its boundary $H=0$ in
the chart of \S2 lies over $\Z[1/2]$, because $H+16R$ is inverted.
Geometrically, the only edges at order four there are at odd $p$,
where both parameters are $q^4-1$ and, as for $p\ne5$ at width five,
the equation is $4E=4E$. A geometric witness for the ordinary failure
at width four occurs at order three instead: the edge $p=3$, $j=1$
exists on this chart, since it inverts $16R$ but not $3$ (here
$c_4=16$ is a unit at three), and the proof of Theorem~\ref{C} gives the principal coefficient
$-4\bar C E$. The nontrivial edge at order four would be
$p=2,j=2,e=1$, with $u/v=(q+1)\Phi_4(q)$. We record it only as a
formal matrix identity in the completed coefficient ring, not as a
computation on the curve: the shifted defect is zero and the
ordinary defect after multiplication by $u$ reduces to $-4\bar C E$.
For the first family's $R=0$ chart at order five the same answers
are zero and $-\bar C E$. These computations
can be made after the strict \'etale cover ordering the branches.
The constructions descend since swapping them negates both generators
and leaves the composite unchanged. In a split torus the identity
and the ordered punctures fix the coordinate uniquely.
Thus the ordinary failure detects the divided Hodge line on the
geometric charts at all three widths (at width four through the
order-three edge). Theorem~\ref{C} does not depend on these examples. There is no exceptional width-five obstruction
from $[5]_{\zeta_5}=0$.
The line factor in (10) cancels exactly this pole. Multiplying a
unit-width unmodified operator by $[5]_q$ on its own formal disk
does not cure ordinary conjugacy: the source multiplier is then
$[5]_{q^5}=5\bmod\Phi_5$. It also fails (9) for the unit-width
construction because the target multiplier is zero modulo $\Phi_5$
and the source multiplier is five. A common external scalar is a
different operation and preserves (9).

\section{Semistable realization}
\emph{Summary.} We resolve a node of width $m$ into a polygon with $m$
sides, which gives a semistable model. We show that at $q=1$ our operator
is the monodromy of the semistable comparison theorem of
Diao--Duan--Yao, which completes Theorem~\ref{B}. We end with the
question of how to reach arithmetic fibres such as the curve
$11{\rm a}1$ at $11$.

\subsection{From one node to a polygon}
Let $\mathcal O_{\mathfrak K}$ be a complete mixed-characteristic discrete
valuation ring with perfect residue field $k$, fraction field of
characteristic zero and uniformizer $\pi$. Take a transverse map
with $S$ a unit times $\pi$ and split node on the special fiber.
Complete the proper curve along its special fiber.
The comparison we need is on the log special fiber over the log
point. The unit in the transverse parameter gives a change of log
chart there. Its differential in the base log direction is zero.
In particular the coefficient of $d\log\pi$ in $d\log S$ is one.

\begin{prop}
After resolving the split node of thickness $m$, pullback from the
log special cubic to the resulting polygon identifies the graph and
differential generators of rational log crystalline cohomology.
In these generators the monodromy of [DDY, Theorems 5.30--5.31]
is $mE$.
\end{prop}
\begin{proof}
Locally absorb a unit and write $XY=\pi^n$. For $n>1$ blow up the
closed node. In the $\pi$-chart the strict transform has equation
$X'Y'=\pi^{n-2}$. In the $X$-chart, putting $\pi=Xb$ gives
$Y/X=X^{n-2}b^n$ and $\pi=Xb$, a regular crossing chart.
The $Y$-chart is symmetric. For $n>2$ the exceptional tangent
conic is two split lines, while for $n=2$ it is the smooth conic
$XY=\Pi^2$, a projective line also in characteristic two.
Thus each decrement by two inserts two components until the last
step, which inserts one if the remaining exponent is two.
The successive exponents are $5,3,1$ or $4,2,0$ in the two
nontrivial examples, with zero meaning that the middle chart is
smooth. For $m=1$ the original semistable log curve suffices.
All the modifications are proper and leave the generic fiber
unchanged.

To compare on the residue field, lift the normalized projective
line with the three sections and the node chart over the log point
$W(k)$, whose generator maps to zero. A gluing unit at the node
can be lifted as a unit. The same subdivision exists on this lift.
Explicitly, on consecutive crossing charts use $x_i y_i=S$ with
\[
 X=S^i x_i,\qquad Y=S^{m-1-i}y_i,\qquad 0\le i<m .
\]
These are monomial identities before setting $S=0$ and identities
of log sections afterwards. Consecutive charts glue by
$x_{i+1}=1/y_i$ where $y_i$ is invertible. They describe the
chain above, as is also seen by removing the end charts and
dividing $X,Y$ by $S$. At the ends they attach to the same
punctured normalization. This constructs a lift of the contraction
for the crystalline de Rham computation.

The normalization sequence on the polygon computes the graph
line as the cokernel of vertex differences on edges. Summing
oriented edge values identifies this cokernel with the coefficient
ring, since a tuple of sum zero is the successive difference
of its partial sums. The pullback of a loop cocycle still has sum
one. Indeed one can extend the constant chosen at one end over
the inserted chain, putting the entire jump on the last edge.
Relative logarithmic differentials satisfy
$d\log X=d\log x_i$ modulo base forms. The normalized differential
therefore has opposite unit residues at the two ends of each
component. It spans the dualizing differentials, since the residue
matching condition forces a common scalar on every component.
The two line comparisons give the assertion on $H^1$ by the
Hodge sequence. Here the differential on $H^1\OO$ vanishes
already because the graph cocycle lifts to de Rham cohomology.
The crystalline computation on the lift is the one explained in
\S3. The comparison with the specialization of (1) can equally
be made by mapping the remaining toric unit to its Teichm\"uller
lift and lifting the \'etale chart. This only uses the special
fiber and the log point.

We detail the sign of the comparison. In [DDY, pp.~75--76,
construction (1)--(5) before Lemma 5.28] monodromy transports
from $p_0$ to $p_1$ and extracts the coefficient of $v-1$ for
$v=p_0(u)/p_1(u)$ in the log self-product. To first order write
$v=1+\epsilon$. On a thickness-$n$ chart the two choices of
identifying the lifts keep $X$ or $Y$ fixed. Keeping $X$ fixed
sends $Y_0$ to $v^nY_1$, whereas keeping $Y$ fixed sends $X_0$
to $v^nX_1$. On the smooth torus use the identity in $Z$.
Thus the node lift fixing $X$ agrees with the torus lift on
the first branch. On the other branch its value on the logarithmic
primitive of $-d\log Y$ differs from the torus value by
$-n\log v=-n\epsilon$. Here a difference of logarithms means
the logarithm of the ratio, defined over the square-zero ideal.
In the descent cocycle taking torus minus node this contributes
$n\epsilon$. Equivalently the first-order homotopy between
two pullbacks of $d\log f$ is the logarithm of the ratio of
the pullbacks of $f$, as follows by differentiation and the
product rule. This is precisely the branch difference used for
$g$ in \S8. Constant cocycles have zero difference. On the
polygon the $m$ contributions of thickness one sum to $m$.
This computes the coefficient on cohomology, independently of
the local choices, which change the cocycle by vertex differences.

The regular model with its divisorial log structure is proper
semistable over $\mathcal O_{\mathfrak K}$. The constant $\Z_p$-local system
is the realization of the unit analytic prismatic $F$-crystal,
with unit log isocrystal, by [DLMS, Definition 3.26 and Corollary
5.2] and [DDY, Theorem 4.19]. Apply [DDY, Theorem 5.30] in degree
one. Over $B_{\rm st}$ it identifies geometric \'etale cohomology
with the log crystalline realization compatibly with Galois action,
Frobenius and monodromy. On the crystalline side total monodromy
is $N\otimes1+1\otimes N_{B_{\rm st}}$ [DDY, Proposition 5.29,
note 24]. On the \'etale side it is the period derivation.
Taking invariants gives the stated matrix on $D_{\rm st}$.
Theorem 5.31 also respects the comparison filtration. We use no
identification of the Hodge line of an arbitrary generic lift
with a particular crystalline eigenline.
\end{proof}

Since $\Lambda$ reduces to $\bar w$ and $G$ to $g$, the unmodified
operator at $q=1$ is exactly the map just computed. This completes
the proof of Theorem~\ref{B}.

\subsection{An arithmetic question}
For example, consider the constant-term deformation of the equation
of $11{\rm a}1$,
\[
 y^2+y=x^3-x^2-10x-20+z,\qquad
 \Delta=-11^5+20008z-432z^2,\quad c_4=496 .
\]
After inverting $6\Delta'(z)$ the coordinate $R=\Delta(z)$ is
\'etale, with $H$ an independent unit. At $z=0$ the node modulo
eleven is $(5,5)$ with tangent slopes $5,6$. The map from the
trait has $R=-11^5$, so the width-one residue acquires the factor
five by pullback of $d\log R$. This yields the familiar pentagon
calculation on the log special fiber. But a toric Adams operation
would have to take the integer $-11^5$ to $(-11^5)^{11}$ at
eleven, whereas a unital endomorphism fixes it.

\begin{question}
Is there a comparison, with explicit replacement for the toric
coefficient maps, relating the boundary system to an arithmetic
deformation of $11{\rm a}1$ and recovering its semistable operator
at eleven? Can such a comparison be made functorial for changes of
uniformizer?
\end{question}

The comparison on the special fiber above provides no such
specialization. In particular a single rational endomorphism on
the de Rham space of the arithmetic curve cannot have all the
desired local values. At seven the same equation is smooth and
the log point contributes zero monodromy (the smooth lift has
trivial base log variation). A rational endomorphism vanishing
after extension to $\Q_7$ vanishes already over $\Q$.

\paragraph{Verification and disclosure.}
The accompanying script \texttt{verify\_log\_habiro.py} uses
SymPy and runs with \texttt{python3 -I verify\_log\_habiro.py}.
It checks only algebraic identities and the explicit examples,
including the discriminants, selected jets, tangent cone, lattice
matrices and cyclotomic principal parts. It does not verify the
comparison theorems, derived descent or integral existence arguments.
AI systems assisted in developing the arguments, drafting the text,
checking references and writing the calculations. The proofs require
independent mathematical review.

\section*{Referee checklist}
\begin{enumerate}
\item \emph{Local input, cited.} Check Cartier type for the twisted
node in \S2 against [KY, Theorem 2]. In (1) the Frobenius twist
must occur once. Compare [K, Theorem 6.3] and [BS, Theorem 16.18].
\item \emph{Arithmetic comparison, new.} In (2)--(3) check the
uniform separation on the product, the choice at two and equivariance
of the smooth envelope comparison. The denominator estimate is
[W, Lemma A.6 and A.11].
\item \emph{Frobenius, mixed.} Check (6) on affines using
[KY, Proposition 5.29], the Fitting ideal argument and the
passage to global sections. Verify stabilization before primitive
completion in \S5 using [W, 3.24, 3.26(b), 3.30--3.33, 3.36,
3.44]. The extension of the kernel identity is new.
\item \emph{Derived descent, new.} Verify (7) on the three
distinguished summands, especially at two. In \S7 check the
coefficient maps, the arithmetic fiber modulo each power, the
index $j$ in the smooth comparison and recovery by (8).
The relative rings and completeness criterion are [W, 2.7,
Theorem 2.9 and Lemma B.2].
\item \emph{Boundary, new.} Check that the fixed lift on the
quotient is for $\bar F/[p]_q$, that $h\Lambda_p$ is invariant and
that both equalizers are taken at finite jet order. Verify (9)
in divided frames and the intrinsic symbol in Theorem~\ref{C}
at widths one, four and five. At width four the $p=2$ edge of \S9
is only a formal identity, since that boundary lies over $\Z[1/2]$.
\item \emph{External dependency.} The level-one identifications in
\S5 and \S7 use [W, Proposition~3.43], together with 3.41--3.44.
In [W] the proof of 3.43 is given as a sketch: it reduces by base
change to the case $\alpha=1$, which is Lemma~3.44 (proved in full).
In \S5 we supply the step from $\alpha=1$ to general $j$ for the
curves at hand, by pulling back the second equivalence of 3.44 along
$\varphi_p^{j-1}$, and we give a second argument for the needed
vanishing from the definition in W 3.20 alone, which bypasses 3.44.
Check this step, including at $p=2$; neither the sketch nor 3.44
treats $p=2$ separately, and our arguments do not invert $2$. Theorem 3.11(a) of [W] is
also proved through 3.43, so our smooth comparison inherits the same
dependence.
\item \emph{Classical comparison.} Check the graph sign and
subdivision in \S10 against the first divided power coefficient
of [DDY, pp.~75--76]. The comparison with periods is cited from
[DDY, Theorems 5.30--5.31]. Only the unmodified specialization
is used.
\end{enumerate}
\end{document}